\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor,needspace}
\definecolor{ink}{HTML}{164E62}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Spin overlap and prediction on locally identical Cayley graphs},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, Gaussian spin glass, site overlap, Cayley graph, cyclic cover, mutual information}}
\newcommand{\E}{\mathbb E}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\ang}[1]{\langle #1\rangle}
\newcommand{\HH}{\mathsf H}
\newcommand{\MI}{\mathsf I}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\diag}{diag}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\allowdisplaybreaks[1]
\title{\bfseries Spin overlap and prediction on\\locally identical Cayley graphs}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 2026\\[3pt]\small\href{https://doi.org/10.5281/zenodo.25741689}{\nolinkurl{https://doi.org/10.5281/zenodo.25741689}}}
\begin{document}
\maketitle

\begin{abstract}
We construct two sequences of finite quotients of one \(32\)-regular Cayley graph. Each quotient is transitive on oriented edges and agrees with the infinite graph on balls of growing radius at every vertex. The second graph in each pair is a cyclic cover of the first. For the zero-field Ising spin glass with independent standard Gaussian bonds, the mean squared site overlap stays bounded away from zero on the base at low temperature. On the cover it is \(N^{-1+o(1)}\) at every fixed positive temperature, where \(N\) is the number of sites.

Given any budget \(b(N)=o(N)\), we can choose the covers so that every message about an equilibrium sample carrying at most \(b(N)\) nats given the bonds has vanishing mean squared posterior spin prediction. Yet revealing one spin in each of \(o(N)\) layers gives a positive lower bound at low temperature. Two-step paths expand within each layer. Along the cycle, complete cuts in an auxiliary random graph limit the number of spins whose orientation a message can predict.
\end{abstract}

\section{Overlap and the cost of predicting a spin}

Suppose every vertex of a large spin glass has the same neighborhood up to a growing radius, and every oriented edge can be mapped to every other by a graph automorphism. How much does that neighborhood tell us about the correlation between two uniformly chosen spins?

On a finite simple graph \(G=(V,E)\) with \(N=|V|\), take the Edwards--Anderson model \cite{EA} with independent standard Gaussian bonds \(J_e\) on the undirected edges. The weight of \(\sigma\in\{-1,1\}^V\) at \(0<\beta<\infty\) is
\[
 \exp\bigg(\beta\sum_{e=xy\in E}J_e\sigma_x\sigma_y\bigg).
\]
Write \(\ang{\cdot}\) for equilibrium expectation given \(J\), allowing independent samples \(\sigma,\tau\) at the same \(J\). Write \(\E\) for expectation over all randomness in its argument. The mean squared site overlap is
\begin{equation}\label{eq:q}
 Q(G)=\E\bigg(\frac1N\sum_{x\in V}\sigma_x\tau_x\bigg)^2
     =\frac1{N^2}\sum_{x,y\in V}\E\ang{\sigma_x\sigma_y}^2 .
\end{equation}

A message \(M\) can be any randomized observation of \(\sigma\) using the bonds. The observer also knows \(J\). We measure the information in nats by \(\MI(\sigma;M\mid J)\) and the prediction score by
\[
 D_G(M)=\frac1N\sum_{x\in V}\E\big[\E[\sigma_x\mid M,J]^2\big].
\]
We may replace any message by the vector of posterior probabilities of the configurations given the message and \(J\). By the tower property this preserves the posterior law, hence both the score and the conditional information. Thus we can take messages in a standard Borel space.

At fixed \(J\) each spin has mean zero and variance one. For observations of a set of spins the score therefore averages the fraction of variance explained at individual sites, the clue of Galicza and Pete \cite[Defs.~1.1--1.4]{GP}. A pin at \(y\) reveals \(\sigma_y\) in the sample. By spin-flip symmetry,
\begin{equation}\label{eq:pin}
 \E[\sigma_x\mid \sigma_y,J]=\sigma_y\ang{\sigma_x\sigma_y}.
\end{equation}
Thus \(Q(G)\) is the score of revealing one uniformly chosen spin together with its location. On a vertex-transitive graph every fixed location gives this score, since the bond law is invariant under graph automorphisms.

\begin{theorem}\label{th:main}
There exist an infinite \(32\)-regular Cayley graph \(\mathcal G\) and a constant \(0<C<\infty\) with the following property. For every nonnegative \(b(N)=o(N)\) there are two sequences of finite connected Cayley quotients \(A_j,B_j\) of \(\mathcal G\). All these graphs are transitive on oriented edges. For each fixed radius, both quotient maps eventually induce isomorphisms on the balls of that radius about every vertex.

The graph \(B_j\) is a cyclic cover of \(A_j\) with \(L_j\) layers of \(s_j=|V(A_j)|\) vertices. Both \(s_j\) and \(L_j\) tend to infinity. Write \(N_j=s_j L_j\). For every fixed \(0<\beta<\infty\), put \(c_\beta=\max\{0,1-C/\beta\}\). Then
\begin{equation}\label{eq:separation}
 Q(A_j)\ge c_\beta,\qquad Q(B_j)=N_j^{-1+o(1)},
 \qquad
 \sup_{\MI(\sigma;M\mid J)\le b(N_j)}D_{B_j}(M)\longrightarrow 0 .
\end{equation}
For any predetermined set \(P_j\) containing exactly one site from each layer,
\[
 D_{B_j}(\sigma_{P_j})\ge c_\beta,\qquad
 \MI(\sigma;\sigma_{P_j}\mid J)\le L_j\log 2=o(N_j).
\]
\end{theorem}

The budget comes first. Once it is specified, we choose how far to extend the cycle. The same choice works for every fixed positive temperature. At \(\beta>C\) the layer pins then give an example of a successful sublinear budget on those very covers.

\subsection{Local agreement and layer geometry}

Pei \cite[Theorem~1 and \S4]{Pei} obtained a separation of site overlaps on graphs of maximum degree three and growing girth, using a cyclic cover to match the laws of rooted balls about uniform vertices. That result treats a transverse field and includes the classical case for any prescribed countable set of sufficiently large inverse temperatures. Here we consider the classical model and enforce agreement at every vertex with one fixed Cayley graph. The symmetry and ball comparisons concern the unmarked graphs. Independent Gaussian marks preserve these symmetries in law.

Montanari, Mossel and Sly \cite[\S2.3]{MMS} suggested connecting copies of a graph cyclically by a few edges in the setting of the ferromagnet conditioned on positive total spin. A related obstruction from very long thin transitive graphs appears in percolation, as discussed by Easo \cite[p.~3]{Easo}. Our interfaces grow in proportion to the layer size, and every edge belongs to the same orbit. We use expansion within layers in place of growing girth.

Every edge crosses from one layer to the next. A step back followed by a step forward can return to a different point of the starting layer. These two-step moves give a uniform Poincar\'e inequality there. At low temperature the replica product \(\sigma_x\tau_x\) varies little on average across an edge, so the inequality forces a large squared overlap within each layer. On the base a single layer accounts for the whole graph.

On the cover we expose a random subgraph in which each component has a fair spin orientation, independently of the others given the subgraph and the bonds. There are \(16s_j\) edges between consecutive layers. A cut that closes all of them is rare, but the cycle can be long enough to contain many such cuts. This bounds the typical component size. A message that predicts many spins must then carry information about many independent orientations.

\section{One generating set and two finite quotients}\label{sec:quotients}

We use right multiplication for steps in a Cayley graph. Split the four matrix indices into \(U=\{1,2\}\) and \(W=\{3,4\}\). For \(i\in U,\ j\in W\), let \(\ell\) be the other index in \(U\) and \(k\) the other index in \(W\). With \(E_{ij}\) denoting a matrix unit, form the set \(\mathcal A\) of sixteen matrices
\[
 a=I+2\varepsilon E_{ij}+2\delta E_{k\ell},
 \qquad \varepsilon,\delta\in\{-1,1\}.
\]
The two matrix units multiply to zero in both orders. Thus \(a\) has determinant one and negating the two signs gives its inverse. Over \(\Z[z,z^{-1}]\) set
\[
 H=\diag(z,z,z^{-1},z^{-1}),\qquad
 s_a=HaH,\qquad S=\{s_a\mid a\in\mathcal A\}.
\]
Let \(\Gamma\) be the group generated by \(S\), and let \(\mathcal G\) be its undirected Cayley graph for \(S\cup S^{-1}\). Call the steps in \(S\) forward. Reducing the matrices modulo two sends every forward step to \(H^2\), which has infinite order since \(z\) is an indeterminate. Every relation therefore has as many forward as backward steps. The assignment \(s_a\mapsto 1\) defines a height homomorphism from \(\Gamma\) onto \(\Z\).

\subsection{Finite layers}

Specialize to an odd prime field \(\F_p\) by sending \(z\) to \(u\in\F_p^\times\) with \(u^4\ne1\). Keep the same letters for the specialized matrices and write \(F=\SL_4(\F_p)\). For an integer \(L\ge3\) take the two graphs
\[
\begin{array}{c|c|c}
 &\text{vertex group}&\text{forward steps}\\ \hline
 A& F&s_a\\
 B& F\times\Z/L\Z&(s_a,1)
\end{array}
\]
with the inverse steps included in each case. The layers of \(B\) are the sets \(F\times\{t\}\). In \(s_a\) the two off-diagonal entries are unchanged from \(a\), so all forward steps are distinct. The diagonals of forward and backward steps are those of \(H^2\) and \(H^{-2}\), respectively. They differ both before and after specialization. This gives degree \(32\) and excludes loops in all three graphs.

For distinct indices write \(e_{rt}(x)=I+xE_{rt}\). Changing just one sign in \(a\) to give \(a'\) yields
\begin{equation}\label{eq:two}
 s_a^{-1}s_{a'}=H^{-1}a^{-1}a'H=H^{-1}e_{rt}(\pm4)H.
\end{equation}
Both signs occur for every ordered pair \(r,t\) in different blocks. These are moves of height zero. We claim they generate \(F\) in the matrix coordinate.

It suffices to omit the common conjugation. Powers give \(e_{rt}(x)\) for every \(x\in\F_p\) across the blocks, since \(p\) is an odd prime. For \(r,t\) in the same block choose \(v\) in the other one and use
\[
 e_{rv}(x)e_{vt}(y)e_{rv}(-x)e_{vt}(-y)=e_{rt}(xy).
\]
In fact every element of \(F\) is a product of a bounded number of elementary row additions \(e_{rt}(x)\), uniformly in \(p\). Clear one column at a time. If the pivot vanishes, add a lower row with nonzero entry in that column, which exists by invertibility. Clear the entries above and below the pivot by row additions. The pivot row has zeros in earlier columns, so this preserves the columns already cleared. The remaining diagonal is a product of at most three diagonals on pairs of coordinates, each pairing one of the first three indices with the fourth. In two coordinates we have
\[
 \diag(d,d^{-1})=w(d)w(-1),\qquad
 w(d)=e_{12}(d)e_{21}(-d^{-1})e_{12}(d).
\]
This proves the claim and the bounded length assertion for arbitrary row additions.

Consequently specialization maps \(\Gamma\) onto \(F\). Combining specialization with height modulo \(L\) gives an image containing \(F\times\{0\}\) and a forward step, hence the full product. Both graphs are connected. Projection from \(B\) to \(A\) is bijective on each neighbor set, and translations in height act freely and transitively on its fibers. Thus \(B\) is a cyclic cover of \(A\).

\subsection{Symmetry and local agreement}

Signed permutation matrices preserving each block act by conjugation and transitively permute the forward steps. Indeed, the permutations choose \(i,j\) and the signs can be adjusted independently on the two disjoint index pairs. A permutation interchanging the blocks sends \(H\) to \(H^{-1}\) and preserves \(\mathcal A=\mathcal A^{-1}\). It therefore sends \(S\) to \(S^{-1}\). On \(B\) combine this operation with negation of the height. Together with left translations these automorphisms act transitively on oriented edges in each graph.

For each \(j\ge1\) we can preserve every nonidentity element of \(\Gamma\) of word length at most \(2j+2\) under specialization. For each such element choose one nonzero entry of its difference from \(I\) and multiply by a power of \(z\) to clear negative exponents. Multiply these integer polynomials together with \(z(z^4-1)\). For arbitrarily large primes \(p\) the product remains nonzero modulo \(p\) and has degree less than \(p\). Take \(u\) to be a nonroot and choose the primes strictly increasing with \(j\).

The radius-\(j\) ball at the identity projects onto the corresponding ball in \(A_j\) by lifting words. A collision would kill a nonidentity element of length at most \(2j\). An extra adjacency would do so at length at most \(2j+1\). Both tests also hold in \(B_j\) by projection to \(A_j\), for any \(L_j\ge3\). Translation gives the assertion at every vertex. Finally \(s_j=|F|\ge p\) by the elementary row subgroup, so the layer sizes diverge.

\section{Expansion within a layer}\label{sec:expansion}

Let \(T\) consist of the sixteen matrices \(e_{rt}(\pm4)\) with \(r,t\) in different blocks. By \eqref{eq:two}, the translations by \(H^{-1}TH\) can all be performed in two steps from a layer back to itself. We need a variance bound with a constant independent of its size.

\begin{lemma}\label{lem:expansion}
For uniform \(x\in F=\SL_4(\F_p)\), every odd prime \(p\) and every \(f\colon F\to\mathbb C\),
\begin{equation}\label{eq:expansion}
 \Var_x f(x)\le K\sum_{w\in T}\E_x|f(xw)-f(x)|^2
\end{equation}
with an absolute constant \(K\). The same holds with \(H^{-1}TH\) in place of \(T\).
\end{lemma}

\begin{proof}
We use the relative property~\((T)\) argument with characters attributed to Burger in Shalom \cite[proof of Theorem~2.1]{Shalom}. For the corresponding estimates with elementary matrices of a fixed level, see Hadad \cite[Theorems~1.4 and~6.2]{Hadad}. We give the finite group proof for the steps in \eqref{eq:expansion}.

If the inequality fails, there is a sequence of groups and mean-zero functions \(f\) of unit \(L^2\) norm such that
\[
 \|R(w)f-f\|_2=o(1)\quad(w\in T),\qquad R(w)f(x)=f(xw).
\]
The translations are unitary. Telescoping gives the same bound for all products of bounded length. In particular we have it for \(e_{rt}(16)\) for every \(r\ne t\), by fourth powers across the blocks and by the commutator in Section~\ref{sec:quotients} within each block.

Fix distinct \(r,v,t\). Restrict the representation to the abelian subgroup
\[
 U_{rvt}=\{I+xE_{rt}+yE_{vt}\mid x,y\in\F_p\}.
\]
The commuting unitary operators have an orthogonal decomposition into character spaces. Index each character by \((a,b)\in(\mathbb R/\Z)^2\) through its values \(e^{2\pi i a},e^{2\pi i b}\) at \(e_{rt}(16),e_{vt}(16)\). These two elements generate \(U_{rvt}\) since \(16\) is invertible modulo \(p\). Let \(\nu(a,b)\) be the squared norm of the projection of \(f\) onto this character space. The resulting probability measure satisfies
\[
 \int\big(|e^{2\pi i a}-1|^2+|e^{2\pi i b}-1|^2\big)\,d\nu(a,b)=o(1).
\]
Thus the mass outside every fixed neighborhood of the origin tends to zero. We need the mass \emph{at} the origin to tend to one.

Conjugation by \(e_{rv}(16)\) and \(e_{vr}(16)\) acts on \((x,y)\) by the two elementary shears with coefficient \(16\). For a normalizing element \(g\), the operator \(R(g)\) carries a character \(\chi\) to the character \(u\mapsto\chi(g^{-1}ug)\). These actions on frequencies are the inverse transposes of the shears. If \(P_\chi\) are the character projections, Cauchy--Schwarz gives
\[
 \sum_\chi\big|\|P_\chi R(g)f\|_2^2-\|P_\chi f\|_2^2\big|
 \le 2\|R(g)f-f\|_2 .
\]
For each fixed integer \(n\) the measure \(\nu\) is therefore invariant up to \(o(1)\) in total variation under
\[
 (a,b)\mapsto(a+16nb,b),\qquad (a,b)\mapsto(a,b+16na).
\]

Represent both coordinates in \([-1/2,1/2)\). Fix an integer \(m\ge1\) and restrict to the punctured square \(0<\max(|a|,|b|)<1/(100m)\). On the part \(|a|\le |b|\), the first shear with \(1\le n\le m\) gives \(m\) disjoint images. Indeed, the changed coordinate has magnitude less than \((1+16m)/(100m)<1/2\), and the ratios \((a+16nb)/b\) belong to disjoint intervals \([16n-1,16n+1]\). The mass of this part is at most \(1/m+o(1)\). Applying the second shear to the other part gives the same bound. The exterior of the square has vanishing mass, so
\[
 \limsup\big(1-\nu(0,0)\big)\le 2/m .
\]
Sending \(m\) to infinity gives \(\nu(0,0)\to1\).

The trivial character space is fixed by every \(u\in U_{rvt}\), whence
\[
 \sup_{u\in U_{rvt}}\|R(u)f-f\|_2\le 2\sqrt{1-\nu(0,0)}=o(1).
\]
There are only finitely many index triples, and their subgroups contain every elementary row addition. The uniform length bound in Section~\ref{sec:quotients} now gives \(\sup_{g\in F}\|R(g)f-f\|_2=o(1)\). But the average of \(R(g)f\) over \(g\) is zero, contradicting \(\|f\|_2=1\). This proves \eqref{eq:expansion}. Conjugation preserves the uniform measure and gives the second assertion.
\end{proof}

\section{One spin per layer}\label{sec:one}

Write \(q_x=\sigma_x\tau_x\). We use the Gaussian energy identity for the link overlap, as in Katzgraber, Palassini and Young \cite[Eqs.~(3)--(5)]{KPY}, one edge at a time. For any edge \(e=xy\) the derivative of \(\ang{\sigma_x\sigma_y}\) in \(J_e\) is \(\beta(1-\ang{\sigma_x\sigma_y}^2)\). Gaussian integration by parts conditional on the other bonds gives
\[
 \beta\E\big[1-\ang{\sigma_x\sigma_y}^2\big]
 =\E\big[J_e\ang{\sigma_x\sigma_y}\big]\le \E|J_e|.
\]
Independence of the replicas given \(J\) yields
\[
 \E(q_x-q_y)^2=2\E\big[1-\ang{\sigma_x\sigma_y}^2\big]
 \le \frac{2\E|J_e|}{\beta}.
\]
Across a path of length two the squared difference is at most twice the sum of the squared differences on its edges. The expectation is therefore at most \(8\E|J_e|/\beta\), including when the path leaves a layer and returns.

Let \(\Lambda\) be a layer of \(B\), or all of \(A\), and set \(s=|F|\). Apply Lemma~\ref{lem:expansion} with \(H^{-1}TH\) to \(q\) on \(\Lambda\) for each realization of the replicas. Since \(q_x^2=1\), the spatial variance is one minus the squared layer average. Taking expectations gives
\begin{equation}\label{eq:layer}
 \frac1{s^2}\sum_{x,y\in\Lambda}\E\ang{\sigma_x\sigma_y}^2
 =\E\bigg(\frac1s\sum_{x\in\Lambda}q_x\bigg)^2
 \ge c_\beta,\qquad C=8K|T|\E|J_e|.
\end{equation}
This proves the bound on \(Q(A)\).

Left translation in the matrix coordinate preserves a layer and acts transitively on it. Thus for every fixed \(y\in\Lambda\), the average of \(\E\ang{\sigma_x\sigma_y}^2\) over \(x\in\Lambda\) equals the full pair average in \eqref{eq:layer}. By \eqref{eq:pin}, revealing \(\sigma_y\) gives a score at least \(c_\beta\) on that layer. Revealing further spins can only increase the expected squared conditional mean at each site by conditional Jensen. Averaging over the \(L\) layers gives the asserted score for any one pin per layer. The pattern of their signs has at most \(2^L\) possible values, hence costs at most \(L\log 2\) nats.

\section{Prediction across the cycle}\label{sec:cuts}

The layer estimate holds for every \(L\). We now bound the score of an arbitrary message on \(B\) in terms of \(s\), \(L\) and its information. Throughout this section \(N=sL\).

\subsection{A signed open graph}

We use the Edwards--Sokal coupling \cite{ES} in the signed form described by Newman \cite[pp.~248--249]{Newman}. His inverse temperature equals \(2\beta\) in our convention. Given the sample \(\sigma\) and the bonds \(J\), open each satisfied edge \(e=xy\), meaning \(\sigma_x\sigma_y=\operatorname{sgn}(J_e)\), with probability \(1-\exp(-2\beta|J_e|)\). Leave all other edges closed. Use independent uniform random variables for the edges, drawn independently of \((J,\sigma,M)\). Write \(\omega\) for the graph of open edges, with signs inherited from \(J\).

At fixed \(J\) the joint weight of \(\sigma,\omega\) has edge factors
\[
 \begin{cases}
 e^{-\beta|J_e|} & \text{if closed},\\
 2\sinh(\beta|J_e|)\,\mathbf 1_{\{\sigma_x\sigma_y=\operatorname{sgn}(J_e)\}}
     &\text{if open}.
 \end{cases}
\]
Indeed, closing a satisfied edge multiplies its Gibbs factor by \(e^{-2\beta|J_e|}\). Consequently, given \((\omega,J)\), the spins are uniform among assignments obeying the open sign constraints. Inconsistent cycles have zero probability. Within each component the signs relative to a chosen vertex are determined, and the spins at the chosen vertices are independent fair signs.

\subsection{The component of a fixed site}

Use the same uniform random variables and drop the satisfaction test. The resulting graph contains \(\omega\). Its edges are independent after averaging over \(J\), each with closing probability
\[
 a_\beta=\E\exp(-2\beta|J_e|)\in(0,1).
\]
Here we use the original independent bonds and uniforms, without conditioning on the sample or message. There are exactly \(16s\) edges across each interface between consecutive layers, one per forward step from each site of the first layer. As \(L\ge3\), different interfaces have disjoint edge sets. Complete closures in this larger graph are independent with probability
\[
 \rho=a_\beta^{16s}.
\]

Let \(\mathcal C(x)\) be the component of \(x\) in \(\omega\). We sum over the two arcs of the cycle as in Pei \cite[\S4]{Pei}. Even if we add all connections within each layer, to reach a layer \(t\) steps clockwise from \(x\) there must be an arc free of complete closures in at least one direction. Counting all sites on every reachable layer gives
\begin{equation}\label{eq:component}
 \E|\mathcal C(x)|
 \le s\sum_{t=0}^{L-1}\big((1-\rho)^t+(1-\rho)^{L-t}\big)
 \le \frac{2s}{\rho}.
\end{equation}

For a pin at \(y\), revealing \(\omega\) as well can only improve the score. With this extra observation a spin is known exactly on \(\mathcal C(y)\) and has conditional mean zero elsewhere. Thus \eqref{eq:pin} and \eqref{eq:component} give
\begin{equation}\label{eq:qcover}
 \frac1N\le Q(B)\le \frac{2}{L\rho},
\end{equation}
where the lower bound counts just the diagonal terms in \eqref{eq:q}.

\subsection{How much information reaches the components?}

We claim that every message satisfies
\begin{equation}\label{eq:information}
 D_B(M)^2\le \frac{4}{L\rho}\MI(\sigma;M\mid J).
\end{equation}
To prove this, put \(W=(\omega,J)\). Fix an ordering of the sites and choose the first vertex in each component \(C\) as its representative. Write \(\xi_C\) for its spin and \(m_C=\E[\xi_C\mid W,M]\). Given \(W\), each spin in \(C\) is a known sign times \(\xi_C\). Adding \(\omega\) to the observations and using conditional Jensen gives
\[
 D_B(M)\le \frac1N\E\sum_C |C|m_C^2.
\]

We first count information with \(W=w\) fixed. Write \(\MI_w,\HH_w,\E_w\) for information, entropy and expectation under this conditional law. The independent fair signs \((\xi_C)_C\) determine \(\sigma\) and conversely. Entropy is additive before observing \(M\) and subadditive afterwards. Hence
\[
 \sum_C\MI_w(\xi_C;M)
 =\sum_C\big(\log 2-\HH_w(\xi_C\mid M)\big)
 \le \MI_w(\sigma;M).
\]
For a sign of mean \(m\) the deficit from entropy \(\log 2\) is
\[
 d(m)=\tfrac12(1+m)\log(1+m)+\tfrac12(1-m)\log(1-m)
 \ge \tfrac12 m^2 .
\]
Indeed \(d(0)=d'(0)=0\), \(d''(m)=1/(1-m^2)\ge1\) on the interior and the endpoint values follow by continuity. Thus \(\E_w m_C^2\le 2\MI_w(\xi_C;M)\). Summing and averaging over \(W\) gives
\[
 \E\sum_C m_C^2\le 2\MI(\sigma;M\mid\omega,J)
 \le 2\MI(\sigma;M\mid J).
\]
The last step uses the fresh randomness in the coupling. In fact \(\omega\) and \(M\) are independent given \((\sigma,J)\), so the chain rule gives
\[
 \MI(\sigma;M\mid J)=\MI(\omega;M\mid J)+\MI(\sigma;M\mid\omega,J).
\]
To account for component sizes, put \(w_C=|C|/N\). By Cauchy--Schwarz, first over the components and then over the randomness,
\[
 D_B(M)^2\le \bigg(\E\sum_C w_C m_C^2\bigg)^2
 \le \bigg(\E\sum_C w_C^2\bigg)\bigg(\E\sum_C m_C^4\bigg).
\]
The second factor is at most \(2\MI(\sigma;M\mid J)\) since \(m_C^4\le m_C^2\). The first factor is the expected fraction of sites in the component of a uniform site. By \eqref{eq:component},
\[
 \E\sum_C w_C^2=\frac1{N^2}\sum_x\E|\mathcal C(x)|
 \le\frac{2s}{N\rho}=\frac{2}{L\rho}.
\]
This proves \eqref{eq:information}.

\subsection{Choosing the length of the cover}

For each layer size \(s=s_j\) from Section~\ref{sec:quotients}, choose an integer \(L=L_j\) such that
\[
 L\ge \exp(s^3),\qquad 1+b(sL)\le L\exp(-s^2).
\]
This is possible because \(b(sL)/L\to0\) as \(L\to\infty\) at fixed \(s\). Uniformly over messages of information at most \(b(N)\), \eqref{eq:information} gives
\[
 D_B(M)^2\le \frac{4b(N)}{L\rho}\le 4e^{-s^2}\rho^{-1}.
\]
For each fixed \(0<\beta<\infty\) we have \(\log(1/\rho)=16s\log(1/a_\beta)=O_\beta(s)\), so the bound tends to zero. By \eqref{eq:qcover},
\[
 0\le\log\big(NQ(B)\big)\le\log(2s)+\log(1/\rho)=o(\log N),
\]
since \(\log N\ge s^3\). This proves the claimed exponent. Finally \(L/N=1/s\to0\), so the pins of Section~\ref{sec:one} have sublinear cost. This completes the proof of Theorem~\ref{th:main}.

\section*{AI assistance}
AI tools contributed to the proof development, literature searches, informal mathematical checks and drafting of this manuscript. The independent checks of the arguments were performed by AI agents. They do not constitute peer review or formal verification.

\end{document}